\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,upquote}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={The denominator for ten nonattacking queens and a finite test for cyclotomic multiplicities},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\rk}{rk}
\newcommand{\ph}{\Phi}
\newcommand{\re}{\operatorname{Re}}
\title{The denominator for ten nonattacking queens and a finite test for cyclotomic multiplicities}
\author{Christopher D. Long}
\date{January 4, 2027}
\begin{document}
\maketitle
\begin{abstract}
The number of placements of ten nonattacking queens on an $n\times n$
board has minimum quasipolynomial period
$164\,249\,358\,725\,037\,825\,439\,200$ and least eventual linear
recurrence order $3269$. We determine the reduced generating function
denominator by a computer-assisted proof involving $178\,624$ symmetry
classes. For a fixed root order $m$, two geometric thresholds reduce a
conjectural multiplicity formula for every number of queens to a finite
test. The thresholds agree through $145$. We prove positivity under a
restriction on boundary ties and determine all poles of root order
greater than $81$ for eleven queens. In particular, $109$ divides the
eleven-queen period.
\end{abstract}

\section{The denominator}

Let $A_q(z)=\sum_{n\ge0}a_q(n)z^n$, where $a_q(n)$ counts unordered
placements of $q$ mutually nonattacking queens on the ordinary
$n\times n$ board. Write $D_q$ for the reduced denominator with
$D_q(0)=1$, and $e_q(m)$ for the exponent of $\ph_m$ in $D_q$.
We use $1-z$ at order one. Inside-out Ehrhart theory
\cite{BZ,CHZ1,CHZ2} gives a quasipolynomial of degree $2q$.
In its unique expansion in frequencies $\zeta^{-n}$, the degree of
the polynomial at a primitive $m$th root $\zeta$ is $e_q(m)-1$
when the frequency occurs. Thus the least period is the lcm of the
orders present. The least order of an eventual constant-coefficient
linear recurrence is $\deg D_q$, since its reversed recurrence
polynomial must clear the reduced denominator.

\begin{theorem}\label{main}
For ten queens,
\[
 D_{10}=D_9\left((1-z)\prod_{m=2}^{57}\ph_m(z)\right)^2.
\]
The least period is $\lcm(1,\ldots,57)=164\,249\,358\,725\,037\,825\,439\,200$.
The least eventual recurrence order is $3269$. The full list of
nonzero exponents is
\[
\begin{array}{c|rrrrrrrrr}
m&1&2&3&4,5&6\text{--}8&9\text{--}13&14\text{--}21&
22\text{--}34,37&35,36,38\text{--}57\\ \hline
e_{10}(m)&21&16&14&12&10&8&6&4&2.
\end{array}
\]
\end{theorem}

With $F_1=F_2=1$, the prediction of Kot\v{e}\v{s}ovec
\cite{K,OEIS}, in the form discussed by Parker \cite{P8}, adds
two copies of each factor through $F_q$ at step $q$. At ten, the
predicted period agrees because $56$ and $57$ both divide
$\lcm(1,\ldots,55)$. The predicted degree $3077$ misses two
copies each of $\ph_{37},\ph_{56},\ph_{57}$ in the accumulated product.

\paragraph{Relation to earlier work.}
Parker \cite{P8} determined $D_8$. Parker and Arellano \cite{PA}
give the first ten coefficients for general $q$ and exponents
through root order eight. Arellano \cite{A} gives a signed sweep
algorithm for all placement sizes on a given board. Parker \cite{PV} exhibited vertices of
denominators $37,56,109$ at sizes nine, ten and eleven, disproving
Fibonacci bounds in \cite{CHZ4}. A vertex alone need not certify a pole.
The author's nine-queen paper \cite{N} proves the localization and
incidence results used below, determines $D_9$ of degree $1269$,
bounds ten-point vertex denominators sharply by $57$, and proves the
exponents for $m\le34$ and $m=37,56,57$ for every $q$.
The remaining twenty orders in Theorem~\ref{main} are settled here.
We recompute $56,57$ as controls. The new structural arguments also
give a shorter way to exclude higher orders. Earlier versions of these
calculations and structural arguments appeared in the project notes
\cite{code}.

\section{Two thresholds and a finite test}

A board slice is the intersection of $[0,1]^{2s}$ with any selection
of attack equalities on labelled points. These equate a pair of
values of $x,y,x+y$ or $x-y$. Coincidences are allowed.
For $m>1$ let $b=b(m)$ be the least $s$ for which a vertex of one
slice has denominator divisible by $m$. We require a single vertex.
For $a=a(m)$ replace the board by a system of $2s-2$ independent
pair differences of the same four types, fixing the first point
at the origin. Allow arbitrary integer right sides for $x,y$
and only zero for the two diagonals. Require that the solution
have denominator divisible by $m$.

\begin{conjecture}\label{conj}
For all $m>1$ and $q\ge1$,
\[
 e_q(m)=2\max(0,q-b(m)+1).
\]
Moreover, for every primitive $m$th root $\zeta$, the coefficient
$L_m(\zeta)$ of $n\zeta^{-n}$ at size $b(m)$ has positive real part.
\end{conjecture}
The multiplicity assertion implies the period prediction in terms of
vertex denominators discussed in \cite{CHZ4}. It distinguishes
individual frequencies even when their orders divide an existing
period, as happens for $35,36$ at nine.

\begin{lemma}\label{bounds}
Both thresholds are nondecreasing under divisibility. Also
\[
 a(\lcm(u,v))-1\le a(u)-1+a(v)-1,\qquad
 1+\lceil\log_2m\rceil\le a\le b\le 2\lceil\log_2m\rceil+1 .
\]
\end{lemma}
\begin{proof}
Identify the two origins of relaxed witnesses to prove the lcm
inequality. At a vertex remove one anchor pin on each axis,
subtracting it from the remaining pins on that axis. Work modulo
translation. The removed coordinates are recovered from integers
and pair differences, so the denominator is unchanged.

We recall the incidence reduction of \cite[Section 4]{N}.
Write $h=s-1$. Choose the more numerous family (axes or diagonals)
as pure, preferring axes in a tie. For pure diagonals use coordinates
$(x+y)/2,(x-y)/2$, whose inverse change is integral. In either case
the pure differences form two forests, with integral offsets.
Contract them separately. The $t\le h$ remaining equations give,
after transposition, a matrix
\[
 \begin{pmatrix}A\\ B\Sigma\end{pmatrix}
\]
of reduced incidence matrices on the same $t$ edges with ranks $r,t-r$
and a diagonal sign matrix $\Sigma$. Indeed each mixed row joins
one pair of components in each forest, possibly a loop. Full rank
forces connectivity. By Laplace expansion the absolute determinant
is bounded by the number of complementary spanning-tree pairs,
at most $\binom tr\le2^h$. It clears the solution denominator.

For the upper bound put $k=\lceil\log_2m\rceil$. Take the $k$ binary
digits of $2^k-m$ in decreasing place value. Start at $(0,0),(1,1)$
with free unit scale. From $(j,j)$, initially $j=1$, use its descending
diagonal and row $e$ for the next digit $e$, obtaining $(2j-e,e)$.
Project vertically to the main diagonal except at the last step.
The rows are present from the start. The first digit is zero and
the successive abscissas increase strictly to $m$. Pin the origin
and last abscissa on the unit board. These operations force the
scale $1/m$, giving $2k+1$ points. Monotonicity is immediate.
\end{proof}

Polynomial dependence of high coefficients on the number of pieces
is developed in \cite{CHZ1,CHZ2,CHZ5} and in the two-level
quasipolynomial framework of Bogart and Woods \cite{BW}.
We isolate one frequency and bound the interpolation degree by
the difference between its two thresholds.

Call $2q-j$ the defect of a degree-$j$ term at size $q$.
Write $g=b-a$.
\begin{theorem}\label{test}
For every $m>1$, $e_q(m)=0$ if $q<b$, and
\[
 e_q(m)\le\max(0,2q+2-a-b).
\]
The multiplicity assertion of Conjecture~\ref{conj} at this order
for all $q$ is equivalent to the following tests at one primitive root.
\begin{enumerate}
\item At sizes $b,\ldots,b+g-1$ all terms of defect less than $2b-1$
at this frequency vanish.
\item For $j=0,\ldots,g$, multiply the coefficient of defect $2b-1$
at size $b+j$ by $j!$. The polynomial of degree at most $g$
interpolating these values has no nonnegative integer root.
\end{enumerate}
When $a=b$, a double pole at $b$ suffices and the leading coefficient
at $q\ge b$ is $L_m(\zeta)/(q-b)!$.
\end{theorem}
\begin{proof}
Use inclusion-exclusion over attack selections. Each connected
selection on $s$ labels counts lattice points in a slice dilated
by $n-1$. The component formula \cite{PA,N} gives the series in a
size variable $t$ for unordered counts as the exponential of the
signed connected counts weighted by $t^s/s!$.

For a term of order $u>1$ and defect $\delta$ in one connected
selection, \cite[Theorem 3]{N} supplies a face of codimension
$c\le\delta$ in the ambient board whose affine index is divisible
by $u$. Indeed the index is the positive generator of the heights
in the lattice of the span of the cone over the face, and a
degree-$j$ term needs cone dimension at least $j+1$. Every vertex
on the face witnesses $b(u)\le s$. There are opposite pins on some
axis, since otherwise a common integral corner solves the equations.
Remove one anchor on each of the $p$ pinned axes. Solve a spanning
tree of attacks by scalar displacements along primitive directions.
The residual rank is $h=c-p-(s-1)$. Set all but $h$ displacements to
zero using a nonsingular minor. Contracting the zero edges gives
a relaxed witness on $h+1$ points. Its denominator clears the index
by restoring the anchors at that dilation. Consequently
\[
 \delta\ge s+a(u)-1.
\]
This step uses only the affine span. The contracted solution need not
fit the board.

Split the exponential as $UV$ by putting frequency one in $U$ and
all other connected terms in $V$, retaining their powers of $n$.
In a product of order $m$ in $V$ on $s$ labels the component orders
$u_i$ have lcm divisible by $m$. The product of their vertex
witnesses is itself a vertex on disjoint labels. By Lemma~\ref{bounds},
\[
 s\ge b,\qquad \delta\ge s+\sum_i(a(u_i)-1)\ge s+a-1.
\]
All defects in $U$ are nonnegative and its defect-zero part is
$\exp(t)$ from singletons. This gives minimum defect at least
$a+b-1$, hence degree at most $2q+1-a-b$ and pole order at most
one higher.

At lower defects than $2b-1$, the support of $V$ at the chosen
frequency ends before size $b+g$. The first test eliminates all
these defects in $V$, inductively in defect and then size, since
$U$ has constant term one. At defect $2b-1$ the support ends at
$b+g$. Write $v_i$ for its coefficient in $V$ at size $b+i$.
Restoring $U$ gives the interpolating polynomial
\[
 P(j)=\sum_{i=0}^g v_i j^{\underline i}
\]
for every nonnegative integer $j$, using falling factorials.
Thus the second test is precise. A nonzero rational coordinate of
$P$ gives a finite list of candidate integer roots unless $P$ itself
is zero, which fails the test. Galois conjugacy gives the other
embeddings. The thresholds can themselves be found by finite search,
reducing the integer offsets modulo each absolute system determinant.
\end{proof}

\section{The sign at equal thresholds}

Suppose $a=b$. At size $b$ and defect $2b-1$ there is just one
nonconstant connected block. Indeed two or more on $b$ labels
would give $a\le1+\sum_i(a(u_i)-1)<b$.
In the proof of Theorem~\ref{test} we must have $h=b-1$, $p=1$
and $c=2b-1$. Thus every contributing singular face is an edge
with pins on one axis. Merging coincident points at a vertex
would contradict minimality. Including the differences within
the two pinned levels as attacks, the only freedoms are two
translations and scale.

Represent such an edge by an integer shape $P$, primitive in
differences, modulo translations and square symmetries. Let $D>w$
be its long and short spans. With long axis vertical, the top and
bottom levels $U,L$ are pinned, and the horizontal translation is free.
The index is $D$ by primitivity, so $m\mid D$. Let $E$ be all
true attacks, of rank $r=2b-3$. Choose as ties $T$ a star of
equalities on each extreme level, $t=|U|+|L|-2$ rows altogether.
An attack selection $S\subseteq E$ contributes exactly when
$\rk(S\cup T)=r$. Such a selection must be connected, since
independent horizontal translations of components would survive.
Write $o_P$ for the number of orientations modulo translation,
including both choices of long axis.

For clarity we specify the specialization of \cite[Sections 2 and 7]{N}
used in our computations. Subtract the last point and choose an integral
linear functional $\ell(P)=1$. Put
\[
 \Lambda_S=\ker S\cap\ker\ell\cap\Z^{2b-2},\quad
 H(v)=\max_{i\in U} v_{iy}-\min_{i\in L}v_{iy},\qquad v_b=0 .
\]
Write $R_S$ for the rational lattice sum of $z^{H(v)}$ over this
lattice, evaluated at $\zeta$. The sum denotes continuation on
the fan of linearity, keeping multivariate monomials until specialization.
The quotient removes the free translation and the integral scale
direction. For vertical translation $y$ and height increment $N$,
the two residual slacks $y+\min_L v_{iy}$ and $N-y-\max_U v_{iy}$
range independently over nonnegative integers. This gives the
factor $(1-\zeta)^{-2}$. The cone over the edge has scale $s\ge0$,
height $Ds$ and free interval of length $(D-w)s$ in lattice units.
Integrating $(D-w)s e^{-Ds}$ gives $(D-w)/D^2$. The board shift
from height $n-1$ to $n$ supplies $\zeta$. The $b!$ labellings cancel
the factorial, giving
\begin{equation}\label{W}
 W_m:=\frac{m^2(1-\zeta)^2}{\zeta}L_m(\zeta)
 =\sum_P\frac{m^2}{D^2}o_P(D-w)
 \sum_{\rk(S\cup T)=r}(-1)^{|S|} R_S .
\end{equation}
Here $L_m$ is the radial limit after multiplying by
$(1-z/\zeta)^2$. No higher pole is possible. The multiplier on
the left is real and strictly negative.

\begin{lemma}\label{line}
If at least one such shape exists and every such shape has $t\le1$,
then $\re L_m(\zeta)>0$ at every primitive root. More generally,
deformation rank one contributes zero real part for any $t$.
\end{lemma}
\begin{proof}
The deformation rank $k=r-\rk S$ is at most $t$, since the tie
map on the deformation space is injective. At rank zero $R_S=1$,
and the spanning subsets have alternating sum $-M(E)<0$ by
the broken circuit theorem \cite{W,R}, since $r$ is odd and the
matroid loopless. A proof is included below.

On a line the two primitive directions have heights $u,v$ with
$u+v>0$ by injectivity. The graph of the minimum height bends
strictly, so both zero-slack rays are extreme in the quotient.
Indeed, decomposition on a ray requires equality in the subadditivity
of $H$, excluding opposite directions, and forces both slacks zero.
A trivial character on either primitive ray would lift to a singular
face of cone dimension three. The quotient lattice is by the saturated
face lattice, so triviality lifts on the whole span lattice of that
face. This contradicts the defect bound for the connected selection.
Thus
\[
 R_S=1+\frac{\zeta^u}{1-\zeta^u}+\frac{\zeta^v}{1-\zeta^v}
\]
is purely imaginary. The rank-zero terms give strict negativity
in \eqref{W}, proving the result.
\end{proof}

There is also a parity observation. If $k=t$, the $t+2$ individual
extreme slacks give coordinates on the quotient by injectivity,
with lattice of finite index in the orthant lattice. Extend the
character to the latter and average over all extensions. Character
orthogonality filters the original lattice. With coordinate values
$z_i$, the normalized summands are $(1-\zeta)^2\prod_i(1-z_i)^{-1}$.
No $z_i=1$ is possible by the same extreme-ray argument. All slacks
equal to one come from translation one and height two, so
$\prod_i z_i=\zeta^2$. Conjugation multiplies each summand by $(-1)^t$.
In particular odd full deformation rank has zero real part.

\section{The two finite enumerations}

Set
\[
 J_{10}=\{35,36\}\cup\{38,\ldots,57\},\qquad
 J_{11}=\{82,\ldots,94,96,109\}.
\]
The bounds of \cite[Lemma 4]{N} apply to relaxed witnesses, since
the incidence and endpoint tests there use only integrality of
the axis offsets and homogeneity of pure diagonals. Through sizes
one to ten the successive upper bounds are
$1,1,2,3,5,8,13,21,37,57$, and at nine the only value above $34$
is $37$. Thus $a(m)\ge s$ on $J_s$ for $s=10,11$.
We describe both searches, including how the upper bound on $a$
for those orders follows from actual edges. All programs and
exact output tables are in \cite{code}.

\subsection{Graph pairs and signs}

To recover an edge take $2s-3$ independent attacks, including ties
as needed, and one width equation. This is a relaxed system.
At ten we need determinants above $34$, excluding $37$, and at
eleven above $81$. We also process arbitrary relaxed systems above
the latter cutoff to bound the eleven-point maximum.

At ten, $t'\le7$ mixed rows give at most $24$ complementary
trees by \cite[Section 4]{N} (we write $t'$ to distinguish ties).
For $t'=8,9$, each graph needs more than $34$ trees.
Rank two gives at most $(t')^2/3$ by counting trees on three
vertices, and rank one is immediate. Deleting a loop does not
change the tree count. Thus only nine rows allow a loop, at most
one in each graph. At eleven, eight or fewer rows give at most
$70$ by the binomial bound. With nine edges the maxima in ranks
four and five are $75,81$ by the graph inventory. Rank three has
at most $(2t'/3)^3/4$ trees by the arithmetic-geometric mean on
the nonzero Laplacian eigenvalues. Thus ten mixed rows are required,
with ranks four and six or five and five, and no loops.

Generate edge multisets on $r'+1$ vertices for each graph rank $r'$,
ordering degrees and identifying relabellings. Test a Laplacian
cofactor, then append loops as above. The numbers in increasing rank
are $(2,5,2)$ at eight edges, $(36,151,164,33)$ at nine (including
repeated loop extensions), and $(45,122,43)$ at ten. A separate
check grows connected graphs by adding one edge at a time and counts
spanning subsets of size $r'$ directly. The distinct nine-edge
counts are $(32,143,158,33)$.

For complementary ranks, exchange the two graphs if needed and fix
the first edge list. Permute the second list, numbering parallel
copies in order of occurrence. Keep least words of parallel classes
under vertex automorphisms. Reversals of incidence columns are
absorbed by signs and endpoint pairings. Compute each incidence
minor in the induced edge order, including permutation parity.
Intersect the supports of complementary minors. If their count
exceeds the cutoff, form the Laplace polynomial in the relative
signs. Its coefficients are products of the two minors times
the Laplace sign. Evaluate all sign patterns by successive
sum-and-difference transforms. Common sign reversal reflects one
coordinate, so half the patterns suffice. Try both matchings of
endpoints separately for each edge, changing the relative sign
when reversing a second incidence column. A point has just one
pair of forest components. Discard lifts using more than $s$ pairs.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Test & Ten & Eleven\\ \midrule
Matched graph pairs & $2\,805\,936\,840$ & $11\,421\,587\,520$\\
Unsigned support above cutoff & $7\,590\,126$ & $225\,489$\\
Retained signs up to reversal & $3\,082\,162$ & $53\,463$\\
Retained endpoint assignments & $3\,391\,430$ & $3\,994$\\
\bottomrule
\end{tabular}
\end{center}

Compute the inverse denominator by dividing the absolute determinant
by its gcd with all cofactors, using fraction-free elimination.
At ten, all surviving inverse denominators above $34$ other than
$37$ equal the determinant magnitude and are at most $57$.
At eleven the inverse denominators above $81$ are exactly $J_{11}$
and equal the determinant magnitude. The other lifts at eleven
give inverse denominators $42,30,24$ at magnitudes $84,90,96$.
In particular a proper divisor cannot supply another order above
$81$. This exclusion precedes every box test.

\subsection{From components to pins}

Every point of a desired edge occurs on a mixed row. Otherwise
the absent point occurs only in pure forests and must be attached
in both coordinates by nonsingularity. Eliminate it by choosing
one incident equation of each type and rerouting the others through
the chosen neighbours. Back substitution is integral in pure
coordinates. For pure axes this gives a smaller relaxed witness,
impossible by the lower bound. In the diagonal case the eight-row
ten-point lifts already use ten distinct pairs. With $s-1$ mixed
rows the axes are pure by convention.

For pure axes the width equation divides a forest component into
two levels. Enumerate all nonconstant binary cuts of one component
in either forest. Every retained lift uses $s$ or $s-1$ component
pairs. In the latter case split the occurrences of one pair between
levels in every possible way. There is no room for another split.
With pure diagonals take each mixed equation in turn as width,
the others homogeneous, and undo the coordinate change. Signs
of width are covered by central reflection. Solve at the determinant
scale, translate the minima to zero, and require distinct points,
primitive differences, the prescribed long span and strictly
shorter other span. Reduce under the eight symmetries. The attack
rank check $2s-3$ and the width condition suffice in the reverse
direction, so spurious lifts cannot introduce false shapes.
Pinning a short extreme yields a vertex of denominator the long
span. The nonempty lists for each $m\in J_s$ therefore show $a=b=s$.

\subsection{Exact signed calculation for ten}

There are $178\,624$ classes. All have $t\le2$, with $4509$
having two ties. For each class two procedures evaluate \eqref{W},
extending the methods of \cite[Section 7]{N}.

In the first, form a matrix of relations among the attack rows.
For a deletion set $J=E\setminus S$ the deformations modulo scale
are precisely relations on the columns indexed by $J$ of this
matrix. Indeed attack evaluations identify the space modulo scale
with the kernel of the relation matrix. The retained rank test
is independence on $J\setminus T$ when $T$ is the tie basis.
One may equally use all ties instead of their basis. Enumerate
independent deletions outside the ties and all choices inside.
Lift rational directions using an attack basis and width, project
off the scale using $\ell$, then use the saturated lattice.

In deformation rank two, two tied pairs give a fan of quadrants
in outward tie differences. A triple gives the fan of
$\max(0,x,y)$ up to a linear function. Pull the rays back and
make them primitive. Add the origin, all open rays and each open
sector, the latter with value
\[
 \frac{\sum_{a\in\Lambda_S\cap((0,1]u+(0,1]v)}z^{H(a)}}
 {(1-z^{H(u)})(1-z^{H(v)})}
\]
for adjacent generators $u,v$. Their index $I$ is the gcd of
the two-row minors of their coordinate matrix by saturation.
Test multiples of $1/I$ in the indicated parallelogram, requiring
exactly $I$ lattice points.

The second procedure starts with a unimodular completion of $P$.
Branch on retaining or deleting successive attacks. For retention
reverse the sign and restrict the integral basis by extended gcd.
If the row already vanishes the branches cancel. Prune only when
the remaining attacks and ties cannot attain full rank. At the
leaves test tie injectivity. Use closed sectors with numerators
from $[0,1)^2$, subtract the closed rays and add back the origin
once in a plane. On a line subtract the duplicated origin.
This uses signed 128-bit lattice intermediates. Both evaluations
use overflow traps and test all specialized denominators.

The two sums agree in $\Q[z]/(\ph_m)$ for every order in the
following table. For $u$ of order $l>1$, use
$(1-u)^{-1}=-\sum_{j=1}^{l-1}ju^j/l$, so $m^2 W_m$ has integral
representatives. The table gives the orbit count and the residue of
$W_m$ at $z=x$ modulo $p$. Each $p$ is prime, $x$ has order $m$
and the denominators are units. Hence even the modular test rules
out vanishing. The two sums share their shape enumeration.

\begin{center}\small
\begin{tabular}{@{}rrrrr@{\qquad}rrrrr@{}}
\toprule
$m$&Classes&$p$&$x$&$W_m$&$m$&Classes&$p$&$x$&$W_m$\\ \midrule
35&70269&100591&37904&91595&47&584&100393&13426&75434\\
36&37274&100153&64668&15757&48&463&100129&83217&35258\\
38&24512&100169&28966&23674&49&191&100549&42280&26232\\
39&15870&100153&85825&41623&50&70&100151&17654&30694\\
40&10297&100361&22780&22142&51&103&100267&16734&7501\\
41&8377&100943&8082&92472&52&32&100049&97696&16686\\
42&3992&100003&98331&41843&53&37&100913&46013&61571\\
43&3652&100019&49573&32651&54&10&100279&64060&20214\\
44&1229&100057&29473&28790&55&23&100981&42131&68289\\
45&1119&100621&54893&81794&56&11&100129&66718&7078\\
46&483&100189&51407&24998&57&26&100207&77248&20904\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{main}]
Theorem~\ref{test} and the table give the exponent $2(q-9)$
on $J_{10}$ for $q\ge10$. For $m>57$ we have $b\ge a\ge11$,
so no pole is possible at ten. Combine with \cite[Theorems 1 and 2]{N}.
Taking the lcm gives the stated period and
$1269+2\sum_{m=1}^{57}\varphi(m)=1269+2000$ gives the degree.
\end{proof}

For every $q\ge10$, orders above $57$ have defect at least $21$.
Thus the coefficients of degrees $2q$ through $2q-20$ have joint
least period equal to the ten-queen period. In particular the
recurrence order is at least $3269+2000(q-10)$.

\subsection{Eleven queens and signs}

\begin{theorem}\label{eleven}
The largest eleven-queen vertex denominator is $109$.
Above order $81$ the poles at eleven are exactly the primitive roots
of orders in $J_{11}$, all double. Conjecture~\ref{conj} holds for
$m\in\{2,\ldots,57\}\cup J_{11}$.
\end{theorem}
\begin{proof}
The eleven-point search gives $1254$ shapes. Exactly $231$ have
one tie and the rest none. For each we verify attack rank $19$
and sum the full-rank signs by deleting sets of independent
columns of the relation matrix. The resulting masses, with
orientations and span weights included, are as follows.
\begin{center}\small
\begin{tabular}{@{}rrrr@{\qquad}rrrr@{}}
\toprule
$m$&Classes&Tied&$-\re W_m$&$m$&Classes&Tied&$-\re W_m$\\ \midrule
82&106&20&85600&90&9&1&4280\\
83&331&58&224248&91&39&5&21352\\
84&86&23&71920&92&14&1&8552\\
85&349&58&239000&93&34&5&19480\\
86&72&16&49888&94&13&2&7552\\
87&89&18&60136&96&13&1&7640\\
88&79&23&63264&109&10&0&3520\\
89&10&0&2992&&&&\\
\bottomrule
\end{tabular}
\end{center}
Lemma~\ref{line} and Theorem~\ref{test} now apply. The relaxed
exclusions also apply to every vertex, proving maximality.
At $109$ the absence of ties gives, for $1\le j\le108$,
\[
 L_{109}(e^{2\pi i j/109})=\frac{880}{109^2\sin^2(\pi j/109)} .
\]
In particular $109$ divides the period, whereas $F_{11}=89$.

For $m\le57$ the successive relaxed bounds and actual poles
give equal thresholds at the first pole sizes of Theorem~\ref{main}
and \cite{N}. To verify the sign through $21$, write Parker's
fraction as $P/(Q\ph_m^e)$ with $Q(\zeta)\ne0$. Propagation gives
\[
 L_m(\zeta)=\frac{(8-b)!}{(e-1)!}
 \frac{P(\zeta)}{Q(\zeta)(-\zeta\ph_m'(\zeta))^e}.
\]
For $22$ through $57$ use the exact sums at nine and ten.
Reduce $W_m(z)+W_m(z^{-1})$ modulo $\ph_m$ to coefficients $r_i$.
In all $56$ cases the rational number $r_0+\sum_{i>0}|r_i|$
is strictly negative (\texttt{ten/full/sign.txt}).
The triangle inequality proves the sign at every embedding.
\end{proof}

The known orders including one have totient sum $1822$. For
$q\ge11$ this gives recurrence order at least $6913+3644(q-11)$.
At eleven the remaining questions concern $58$ through $81$.
For the thresholds alone, \texttt{thresholds/edges.txt} supplies
$85$ additional witnesses. Check the primitive differences, distinct
points, long span $m$, strictly shorter transverse span and attack
rank $2s-3$. The size is eleven on $58$ through $81$ and twelve
on the other listed orders. The preceding exclusions prove
\[
 a(m)=b(m)\quad(2\le m\le145).
\]
In particular every order from $110$ to $145$ has first vertex
size twelve. Finding one edge does not exclude cancellation.

\section{Multiple ties}

A sign proof for each orbit separately would fail. At order $24$
consider the nine points
\[
 (0,0),(2,0),(6,0),(1,1),(0,2),(2,4),(10,4),(0,14),(10,24).
\]
Writing $f_j=z^j/(1-z^j)$, the open-sector rule gives the contribution
to $W_{24}$ divided by $448$ as
\[
 f_5+f_8+f_{13}-f_{12}f_{17}-f_{17}f_{20}-f_{20}f_{12}.
\]
At $z=e^{2\pi i\,7/24}$ its real part is
$-3/2+\sqrt6/4+\sqrt3/2+3\sqrt2/4>0$ by the cotangent formula.
Thus this orbit contributes negatively to $\re L_{24}$.

For a flat $F$ of the attack matroid let $M(F)$ be the absolute
alternating sum of subsets spanning $F$ within $F$. Write $R_F$
for the common normalized series of those subsets.
\begin{lemma}\label{charge}
For $0\le k\le t$,
\[
 \sum_{\substack{\rk F=r-k\\\rk(F\cup T)=r}} M(F)
 \le \binom tk M(E).
\]
\end{lemma}
\begin{proof}
Order $T$ first. In the signed sum toggle the greatest element
in the span of the selected elements strictly later than it,
if such an element exists. This preserves span and is an involution.
The survivors are bases containing no broken circuit (a circuit
minus its least element), as in \cite{W,R}. A lexicographically
least basis survives. This proves the sign and nonzero magnitude
used above.

Extend each surviving basis of $F$ by scanning $T$ in order
and adjoining independent elements. An omitted element in $F$
has its fundamental circuit in $F$. For an omitted element outside
$F$ that circuit uses an added tie, earlier than the element if
it is not a tie. An omitted tie was already spanned when scanned,
so again an earlier added tie occurs. Thus the new basis survives.
It and the set of $k$ additions recover the original basis and
its closure, proving the inequality.
\end{proof}

Define $C(f)=\tfrac12\max(0,r_0+\sum_{i>0}|r_i|)$ using the
remainder of $f+\overline f$ as above. It is subadditive and
positively homogeneous. Let $-G$ be the real sum in \eqref{W}
over $t\le1$ and $B$ the sum of $C$ applied separately to the
remaining orbit contributions. Thus $B<G$ suffices.
For $t=2$, Lemma~\ref{charge} bounds the total corank-two mass
by $M(E)$. Rank-one deformations have zero real part.
Consequently one may bound each exceptional orbit's cost by
\[
 \frac{m^2}{D^2}o_P(D-w)
 \sum_{\substack{\rk F=r-2\\\rk(F\cup T)=r}}
 M(F) C(-R_F-1),
\]
since the unused full-rank contribution is nonpositive.
One can also split a flat into separate positive weights with
the same total. For first occurrences at nine and ten, every
exceptional shape has two ties. Keeping the plane contributions
separate gives $B\le B_{\rm planes}<0.31G$, and the orbit calculation
gives $B<0.30G$. These are finite integer comparisons after scaling
by $2m^2$ (\texttt{thresholds/flatcost.txt} and
\texttt{positivity/budget.txt}). The largest plane ratio is about
$0.30137$ at $36$. Lemma~\ref{charge} alone does not control $C$.

\section{How far apart can the thresholds be?}

\begin{theorem}
With $c=\sqrt{27/8}$ and $\phi=(1+\sqrt5)/2$,
\[
 1+\log_c m\le a(m)\le b(m)
 \le\log_\phi m+O(\log m/\log\log m).
\]
In particular $\limsup_{m\to\infty}(b-a)/\log_2m\le0.300746$.
The largest size $2b-a$ in Theorem~\ref{test} is at most
$(1.741166+o(1))\log_2m$.
\end{theorem}

We include the graph estimate needed for irregular multigraphs.
Compare McKay's regular case \cite{M} and the nonbacktracking
determinant method in \cite{FZ}. We make no priority claim for
the graph inequality. Use natural logarithms and $0\log0=0$.

\begin{lemma}
For a connected multigraph with $t>0$ edges, rank $r$ and $\tau$
spanning trees,
\[
 \log\tau\le t H_0(r/t),\qquad
 H_0(y)=-y\log(y/2)+(2-y)\log(1-y/2)-(1-y)\log(1-y).
\]
\end{lemma}
\begin{proof}
Omit loops until the final average. Choose a root and let $d_i$
be the degree of each other vertex, including $b_i$ edges to the
root. Orient each internal edge both ways, with reversal denoted
by a bar. For $\epsilon>0$ iterate simultaneously on arcs $e$
from $i$, starting at $d_i+\epsilon$,
\[
 x_e\ \leftarrow\ d_i+\epsilon-
       \sum_{f:i\to *,\ f\ne e}1/x_{\bar f}.
\]
The iteration decreases to a fixed point bounded below by
$1+b_i+\epsilon$. The limit is nondecreasing in $\epsilon$.
Set $D_i=d_i+\epsilon-\sum_{f:i\to *}1/x_{\bar f}$.
Even as $\epsilon\downarrow0$, $D_i$ has positive limit. This is
clear for root neighbours. Along a shortest path from the root,
each successive outward arc has limiting $x_e>1$ by the incoming
arc from the previous step. Thus the reverse reciprocals leave
a strictly positive difference at the next vertex.

Put $T_{ef}=1/x_{\bar f}$ when $f$ follows $e$ without immediate
reversal, and zero otherwise. For $z_e=x_{\bar e}-1>0$,
$(Tz)_e=z_e-b_j-\epsilon$ at head $j$ of $e$. Thus the spectral
radius is below one and
$\log\det(I-T)=-\sum_{k\ge1}\operatorname{tr}(T^k)/k\le0$.
For an internal edge from $i$ to $j$ put $A=x_e,B=x_{\bar e}$,
so $D_i=A-1/B$. With $L$ the reduced Laplacian,
\[
 \det(I-T)=\prod_{\{e,\bar e\}}(1-1/(AB))\,
 \frac{\det(L+\epsilon I)}{\prod_i D_i}.
\]
Indeed $T=UV-J$, where $U_{ei}$ indicates head $i$, $V_{if}$
indicates tail $i$ divided by $x_{\bar f}$, and
$J_{e,\bar e}=1/x_e$ with all other entries zero. Factor $I+J$
and use the rectangular determinant identity. In
$I-V(I+J)^{-1}U$ each outgoing arc adds $1/(AB-1)$ to the diagonal
and $-A/(AB-1)$ at its neighbour. Thus row $i$ is that of
$L+\epsilon I$ divided by $D_i$. Empty arc sets give the same identity.

Pass to the limit and apply the matrix-tree theorem. Assign to the
two ends of an internal edge shares $p=(B-1)/(AB-1)$ and
$q=(A-1)/(AB-1)$. Use $p=1/D_i,q=0$ on edges to the root.
Then $p+q\le1$, and shares at any nonroot vertex sum to one,
since $pD_i=1-1/B$ internally. Define
\begin{align*}
 h(p,q)={}&-p\log p-q\log q+(1-p)\log(1-p)\\
 &+(1-q)\log(1-q)-(1-p-q)\log(1-p-q).
\end{align*}
Substitution gives $h=p\log D_i+q\log D_j-\log(1-1/(AB))$
internally and $h=p\log D_i$ on root edges. Thus
$\log\tau\le\sum h$. At fixed $y=p+q$, the derivative with respect
to $p$ is $\log(q(1-q)/(p(1-p)))$, so equal shares maximize $h$,
giving $H_0(y)$. Now $H_0''(y)=-1/(1-y)-1/y+1/(2-y)<0$.
Restore loops with zero shares. Jensen's inequality applies since
the sum of all $y$ is $r$.
\end{proof}

\begin{proof}[Proof of the threshold estimates]
In the incidence reduction, complementary pairs are bounded by
the geometric mean of the tree counts. Concavity and complementary
ranks bound this by $\exp(tH_0(1/2))=c^t$ for $t\le s-1$ mixed rows.
This proves the lower bound.

For the upper bound use the Fibonacci spiral of \cite{CHZ4} to encode digits. Take $r\equiv3\bmod4$, $r\ge3$ and $F=F_r$.
From $(0,0),(1,1)$ take steps of size $F_{j-1}$ in both coordinates
for $3\le j\le r$, cycling through signs
$(+,-),(-,-),(-,+),(+,+)$. At
step $j$ the coordinate traversed without extension has span
$F_{j-1}$ and the coordinate extended has span $F_{j-2}$.
Their roles alternate. This proves by induction that the final
spans are $F,F_{r-1}$ and the last point is the lower right
corner with abscissa $F_{r-1}\le R\le F$. For the lower bound on
$R$, the previous right extreme is nonnegative. Each step is
forced by a diagonal and a previous row or column.

Keep a free unit and supply rows $0,\ldots,F-1$ and corresponding
diagonal points at cost $O(F)$. From $(j-1,j-1)$ use column $j-1$
and row one, then the descending diagonal to $(j,0)$, then the
vertical to $(j,j)$. Reuse existing points. Given $(u,u)$ and
$0\le d<F$, draw the spiral at scale $u$ about the origin. Intersect
its last column with row $d$, obtaining $(Ru,d)$, then the
descending diagonal with row zero to get $(Ru+d,0)$. Project
to the main diagonal if another block is needed. This costs at
most $r+1$ added points.

For $m\ge F^2$ write $m=Fu+d$. Divide $u$ successively by $R$
with remainder until the quotient lies between $1$ and $F-1$.
Read the remainders backwards to build $u$, then apply the last
block with digit $d$. The earlier spiral rectangles are nested
by scale about the origin. Previous outputs are at most $u$ and
the initial grid fits since $u\ge F$. The final digit extends
only the right boundary by $d$, giving width $Fu+d$ and height
$F_{r-1}u<m$. Pin both long extremes and one short extreme.
The original diagonal unit forces denominator exactly $m$.
Thus $b(m)\le O(F)+(r+1)(1+\log_R m)$. Take the largest allowed
$r$ with $F\le\sqrt{\log m}$ for large $m$. Then
$r=\Theta(\log\log m)$ and $\log R=r\log\phi+O(1)$.
Subtraction gives the asserted constants.
\end{proof}

\section{Reproducibility and scope}

The pinned source \cite{code} includes all computational inputs.
From its root, use GNU C++17 with OpenMP, Python with SymPy and
GNU coreutils. The following commands regenerate the finite tests.
\begin{verbatim}
export PYTHONPATH=.
out=$(mktemp -d)
python verify.py
QUEEN_SHAPES="$out/p9" bash nine/check.sh
QUEEN_SHAPES="$out/p10" bash ten/full/check.sh
bash positivity/check.sh
bash positivity/budget.sh "$out/p9" "$out/p10"
python thresholds/check.py
python thresholds/trees.py
bash thresholds/flatcheck.sh "$out/p9" "$out/p10" |
  diff -u thresholds/flatcost.txt -
\end{verbatim}
The \href{https://github.com/long-mathematics/queen-polynomials/blob/987dedb90f0c2f3f5a2040dde44d03c8d60e510e/audit/ten.md}{supplemental audit} checks the graph
inventory and the rank and symmetry of each ten-point shape.
It shares the edge matching and pin search. The proof uses Parker's
eight-queen theorem and the earlier localization and incidence
theorems. It leaves open equality of thresholds in general, universal
positivity, and the full eleven-queen denominator.

\paragraph{Disclosure.}
OpenAI ChatGPT and Codex were used for mathematical reasoning,
programming, checks, literature searches and drafting. The text
was primarily AI-generated. The author takes responsibility for
the work. This article is distributed under the
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons
Attribution 4.0 International license}.

\end{document}